\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,tikz,xurl}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\codeurl}{https://github.com/Nth-Research-Collective/research/tree/main/projects/gamarnik-katz-undecidability}

\title{Empty-start stability of lossless priority networks is undecidable below 90\% load}
\author{Ian D'Ambrosio\\Nth Research Collective\\\texttt{ian@nthresearch.org}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Gamarnik and Katz (2009) proved that stability of deterministic
multiclass queueing networks under static buffer priorities is
undecidable. They allowed finite buffers and zero service times, and
conjectured that the result still holds with only infinite buffers and
nonzero service times. We prove this for networks that start empty. The
stability problem is recursively enumerable complete, even when every
arrival stream has period $18$ and the nominal load is at most $89/100$
at every station. One computable reduction works for two rules that order
simultaneous arrivals and service completions. The reduction stores a
register in the length of a run during which one station of a pair sends
jobs to the other, and it executes a register program with a circuit made
of priority queues. The theorem is stated in a discrete-tick model and
proved in Lean~4. A proof on paper transfers it to the continuous-time
model of Gamarnik and Katz. We do not treat stability from every initial
state.
\end{abstract}

\section{Model and result}\label{sec:model}

Gamarnik and Katz~\cite{GK2009} considered the following decision problem.
The input is a deterministic multiclass queueing network, a nonpreemptive
static buffer priority policy, and a vector of initial queue lengths. The
question is whether the total number of jobs stays bounded. They proved
that this problem is undecidable for networks whose buffers may be finite
and whose service times may be zero, and they conjectured the same result
for infinite buffers and nonzero service times. Section~6
of~\cite{GK2009} says that they had no proof of this.
Gamarnik~\cite{G2002} had earlier proved undecidability for a generalized
priority policy. Gamarnik and Katz~\cite{GK2015} later proved it for the
deterministic Skorokhod problem with the starting state as part of the
input.

\paragraph{Network model.}
A \emph{network} consists of a positive integer $K$, a finite list of job
classes, and a finite list of arrival streams. One time unit is $K$
ticks. Class $c$ has a station $s(c)$ and a service time of $d_c\ge 1$
ticks. The position of a class in the list is its priority, and a smaller
position means a higher priority. Stream $i$ has a phase
$t_i\in\{0,\dots,18K-1\}$ and a nonempty finite route $r_i$ of classes.
It releases one job at each tick $t_i+18K\ell$, $\ell=0,1,2,\dots$. A job
visits the classes of its route in order and leaves the network after the
last one. Buffers are infinite, so no job is lost. Each station has one
server. The server never idles while a job waits, takes a waiting job of
the highest priority, serves jobs of one class in the order of their
arrival, and does not interrupt a service. In time units, all service
times are positive rational numbers and every stream has period $18$.

The \emph{nominal load} of station $s$ is
\[
  \rho_s=\frac{1}{18K}\sum_i\ \sum_{c\in r_i,\ s(c)=s} d_c ,
\]
where repeated visits count separately. The network is \emph{admissible}
if it satisfies the conditions above and $\rho_s\le 89/100$ for every
station $s$.

\paragraph{Simultaneous events.}
The network starts empty at tick $0$. At each tick, every service that
ends at this tick is completed first. The \emph{arrivals} of the tick are
the completed jobs that have another class to visit and the jobs that the
streams release. The completed jobs come first, in a fixed order of the
stations, followed by the released jobs in the order of the streams. This
fixes the order of simultaneous arrivals of one class. We consider two
rules.
\begin{itemize}
  \item \emph{Arrivals-first}: the arrivals join the queues, and then each
        free server starts a waiting job, if there is one.
  \item \emph{Old-waiters-first}: each free server first starts a job that
        was already waiting before this tick, if there is one. Then the
        arrivals join the queues, and each server that is still free
        starts a waiting job, if there is one.
\end{itemize}
A network is \emph{stable from the empty state} under a rule if the total
number of jobs, waiting or in service, is bounded over all ticks. Let
$\mathrm{Stable}(o)$ be the set of admissible networks that are stable
from the empty state under rule $o$.

\begin{theorem}\label{thm:main}
\begin{enumerate}
  \item For each of the two rules $o$, the set $\mathrm{Stable}(o)$ is
        recursively enumerable.
  \item For every recursively enumerable set $Z\subseteq\mathbb{N}$ there
        is a computable function $f$ from $\mathbb{N}$ to admissible
        networks such that, for every $n$ and for both rules $o$,
        \[
          n\in Z \iff f(n)\in\mathrm{Stable}(o).
        \]
\end{enumerate}
\end{theorem}

If $Z$ is not decidable, then part~2 shows that $\mathrm{Stable}(o)$ is
not decidable. The Lean statement of Theorem~\ref{thm:main} is
\texttt{Challenge.frozen}, and \texttt{Solution.answer} proves it.
Section~\ref{sec:verify} says how to check the proof. The paper gives the
construction and the argument. The proofs of Proposition~\ref{prop:frame}
and Lemma~\ref{lem:sim} are outlines, and their complete proofs are in
Lean. Section~\ref{sec:gk} transfers the theorem
to the model of~\cite{GK2009}. That section is proved on paper only.

\section{Overview of the reduction}\label{sec:overview}

We divide time into \emph{frames} of length $9$ and measure an
\emph{offset} from the start of a frame. A job that must arrive at a fixed
offset of every frame needs two streams of period $18$, one for even
frames and one for odd frames.

Each register of a register machine is stored in a pair of stations. In a
\emph{run}, one station of the pair is the \emph{sender} and the other is
the \emph{receiver}. The sender passes its stored low-priority jobs to the
receiver, where they arrive as jobs of higher priority. Meanwhile the
receiver collects new low-priority jobs, one per frame, and does not serve
them. When the receiver has served all jobs that the sender passed to it,
the roles change. A run of $m$ frames thus leaves a stock of $m$ jobs at
the receiver, which is the next sender. One
control job is only partly served when the roles change, and its residual
service changes the next run length by $-1$, $0$ or $+1$. The register
value $v$ is stored as run length $v+1$.

The first frame of a run differs from the others in one observable way: a
low-priority job completes at a fixed early offset. A detector reports
this event to a controller. The controller is a finite Boolean circuit of
priority queues that performs Algorithm~1 once in each frame.

Section~\ref{sec:pair} proves the run rule for one pair
(Lemma~\ref{lem:run}). Section~\ref{sec:controller} builds the detector
and the circuit and shows that one frame of the network performs one step
of Algorithm~1 (Proposition~\ref{prop:frame}).
Section~\ref{sec:reduction} shows that the network simulates the register
program (Lemma~\ref{lem:sim}) and proves Theorem~\ref{thm:main}.

\paragraph{Register programs.}
A program is a finite list of instructions over registers
$0,\dots,R-1$. The instruction $\mathrm{INC}(r,l)$ adds one to register
$r$ and goes to line $l$. The instruction $\mathrm{DEC}(r,l,l')$
subtracts one and goes to line $l$ if register $r$ is positive, and
otherwise goes to line $l'$ without a change. The third instruction is
$\mathrm{HALT}$. All registers start at $0$. In a \emph{well-formed}
program, $R\ge1$, the first line exists, and all register and line numbers
are in range.

\begin{figure}[t]
\centering
\fbox{\begin{minipage}{.95\linewidth}
\small
\textbf{Algorithm 1 (one frame of the controller).}
The program is fixed. The memory holds \textit{ready}, the line
\textit{pc}, $\textit{phase}\in\{1,2,3\}$, the bits \textit{just} and
\textit{zero}, and for each register $r$ the current sender
$\textit{snd}[r]\in\{A,B\}$ and the command $q[r]\in\{1,2,3\}$. In frame
$0$, \textit{ready} is false.
\begin{enumerate}\setlength{\itemsep}{1pt}
  \item (Section~\ref{subsec:setup}) If \textit{ready} is false: set
        \textit{ready} to true, \textit{pc} to the first line,
        \textit{phase} to $1$, \textit{just} and \textit{zero} to false,
        and $\textit{snd}[r]=A$, $q[r]=1$ for every $r$. Go to step~5.
  \item (Section~\ref{subsec:det}) For each $r$, let $\textit{sw}[r]$ be
        the detector report of the station of pair $r$ that is not
        $\textit{snd}[r]$. If $\textit{sw}[r]$ is true, exchange
        $\textit{snd}[r]$ and set $q[r]=2$.
  \item (Section~\ref{subsec:protocol}) Let $\textit{was}=\textit{just}$
        and set \textit{just} to false.
  \item (Section~\ref{subsec:protocol}) If line \textit{pc} is
        $\mathrm{INC}(r,l)$ or $\mathrm{DEC}(r,l,l')$ and
        $\textit{sw}[r]$ is true:
        \begin{itemize}\setlength{\itemsep}{0pt}
          \item in phase $1$, set \textit{phase} to $2$ and \textit{just}
                to true;
          \item in phase $2$, set \textit{phase} to $3$ and
                $\textit{zero}=\textit{was}$. Set $q[r]=1$ for
                $\mathrm{INC}$, $q[r]=2$ for $\mathrm{DEC}$ if
                \textit{was} is true, and $q[r]=3$ for $\mathrm{DEC}$ if
                \textit{was} is false;
          \item in phase $3$, set \textit{phase} to $1$. Set \textit{pc}
                to $l'$ for $\mathrm{DEC}$ if \textit{zero} is true, and
                to $l$ otherwise.
        \end{itemize}
  \item (Section~\ref{subsec:selectors}) For each $r$, release the control
        jobs of~\eqref{eq:releases} with sender $\textit{snd}[r]$ and
        $q=q[r]$.
\end{enumerate}
\end{minipage}}
\end{figure}

\begin{table}[t]
\centering
\begin{tabular}{lll}
\toprule
Symbol & Meaning & Value\\
\midrule
$R$ & number of registers and of station pairs & from the program\\
$G$ & number of gates in the circuit of one parity & from the program\\
$K$ & ticks per time unit & $10{,}000\,(G+10)$\\
$e$ & service time of a low-priority job & $1/100$\\
$\epsilon$ & delay that encodes the bit $0$ & $10$ ticks, $10/K$\\
$d$ & service time of a probe & $1$ tick, $\epsilon/10$\\
$a_g$ & early input offset of gate $g=0,\dots,G-1$ & $0.02+10g\epsilon$\\
$q$ & command to a pair & $1$ (add one), $2$ (hold), $3$ (subtract one)\\
$(n,p)$ & state of a pair at a run boundary & $n\ge0$, $p\in\{1,2,3\}$\\
$m$ & run length in frames & $n+2-p$\\
\bottomrule
\end{tabular}
\caption{Parameters. In particular $\epsilon\le e/100$.}
\label{tab:params}
\end{table}

\section{A pair of stations}\label{sec:pair}

Each of the two stations $A,B$ of a pair serves four classes with priority
$P>Q>H>L$.
\begin{center}
\begin{tabular}{ccl}
\toprule
Class & Service time & Next visit\\
\midrule
$P$ & $5$ & none\\
$Q$ & $2$ & none\\
$H$ & $1$ & none\\
$L$ & $e=1/100$ & detector of this station, then $H$ at the other station\\
\bottomrule
\end{tabular}
\end{center}
Each station receives one new $L$ job at offset $0$ of every frame. A
completed $L$ job spends time $2\epsilon$ at the detector and then joins
class $H$ of the other station. The controller releases one $P$ job and
one $Q$ job to each station in each frame, at these offsets:
\begin{equation}\label{eq:releases}
\begin{array}{c|cc}
 & P & Q\\ \hline
\text{receiver} & 9+1/2 & 1/2\\
\text{sender with command }q & 9-q & 9+1/2
\end{array}
\end{equation}
An offset of $9+1/2$ is offset $1/2$ of the next frame.

Consider the time of a frame start, after the completions at that time
and before the arrivals and new services. The pair is in \emph{boundary
state} $(n,p)$ with new receiver $A$ and new sender $B$ if the following
holds.
\begin{itemize}
  \item $A$ has no waiting job. Its server has a $P$ job with residual
        service $5-p$. One earlier $Q$ job will arrive at $A$ at offset
        $1/2$.
  \item $B$ has $n$ waiting $L$ jobs and no other job. One earlier $P$ job
        will arrive at $B$ at offset $1/2$.
  \item No $L$ job is at a detector, and no other earlier control job is
        due.
\end{itemize}

\begin{lemma}[Run rule]\label{lem:run}
Let a pair be in boundary state $(n,p)$ with new receiver $A$ and new
sender $B$, and let $m=n+2-p\ge1$. Release control jobs
by~\eqref{eq:releases} for $m$ frames with receiver $A$, sender $B$ and a
fixed command $q\in\{1,2,3\}$. Under each of the two rules:
\begin{enumerate}
  \item After $m$ frames the pair is in boundary state $(m,q)$ with new
        receiver $B$ and new sender $A$.
  \item Number the frames of the run $0,\dots,m-1$. The only $L$
        completion at offset $e$ in these frames is at $B$ in frame $0$.
        In frame $m$, station $A$ completes an $L$ job at offset $e$.
\end{enumerate}
\end{lemma}

By part~1, the next run has length $m+2-q$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.78cm,y=0.8cm,font=\small]
  \node[anchor=east] at (-0.15,1.85) {$A$};
  \node[anchor=east] at (-0.15,0.35) {$B$};
  \draw[fill=gray!25] (0,1.5) rectangle (3,2.2) node[midway] {$P$};
  \draw[fill=gray!8] (3,1.5) rectangle (5,2.2) node[midway] {$Q$};
  \draw[fill=gray!8] (5,1.5) rectangle (7,2.2) node[midway] {$Q$};
  \draw[fill=blue!12] (7,1.5) rectangle (8,2.2) node[midway] {$H$};
  \draw[fill=blue!12] (8,1.5) rectangle (9,2.2) node[midway] {$H$};
  \draw[fill=blue!12] (9,1.5) rectangle (10,2.2) node[midway] {$H$};
  \draw[fill=gray!25] (10,1.5) rectangle (15,2.2) node[midway] {$P$};
  \draw[fill=gray!8] (15,1.5) rectangle (17,2.2) node[midway] {$Q$};
  \draw[fill=blue!12] (17,1.5) rectangle (18,2.2) node[midway] {$H$};
  \draw[line width=1.6pt,orange] (0.03,0) -- (0.03,0.7);
  \node[font=\scriptsize] at (0.45,0.98) {$3\times L$};
  \draw[fill=gray!25] (0.5,0) rectangle (5.5,0.7) node[midway] {$P$};
  \draw[fill=gray!25] (8,0) rectangle (13,0.7) node[midway] {$P$};
  \draw[fill=gray!8] (13,0) rectangle (15,0.7) node[midway] {$Q$};
  \draw[line width=1.2pt,orange] (15.02,0) -- (15.02,0.7);
  \node[font=\scriptsize] at (15.2,0.98) {$1\times L$};
  \draw[fill=gray!25] (17,0) rectangle (18,0.7) node[midway] {$P$};
  \draw[dashed] (9,-0.35) -- (9,2.6);
  \draw[->] (0,-0.35) -- (18.5,-0.35);
  \foreach \x in {0,3,5,7,8,9,10,13,15,17,18}
    \draw (\x,-0.27) -- (\x,-0.43) node[below,font=\scriptsize] {\x};
\end{tikzpicture}
\caption{The run from boundary state $(2,2)$ with $q=1$. It has length
$m=2$. The four $L$ jobs of $B$ take time $e$ each and are drawn as thick
lines. At time $18$ the last $P$ job of $B$ has residual service $4$ and
$A$ has two waiting $L$ jobs, so the new boundary state is $(2,1)$. The
next run has length $3$.}
\label{fig:run}
\end{figure}

\begin{proof}
We first describe a schedule for $A$ and then show that $B$ delivers the
$H$ jobs that this schedule needs in time.

\emph{Schedule of $A$.} In frame $0$, station $A$ serves the residual $P$
job on $[0,5-p)$, two $Q$ jobs on $[5-p,9-p)$ and $p$ jobs of class $H$ on
$[9-p,9)$. In each later frame it serves one $H$ job on $[0,1)$, a $P$ job
on $[1,6)$, a $Q$ job on $[6,8)$ and one $H$ job on $[8,9)$. The $P$ and
$Q$ jobs all arrive at offset $1/2$, which is before their service starts.
Therefore $A$ follows this schedule under both rules if each $H$ job
arrives strictly before its service starts. In that case $A$ serves no
$L$ job during the run and sends no $H$ job to $B$.

\emph{Schedule of $B$.} Assume that no $H$ job arrives at $B$. The $P$
jobs of $B$ arrive at offset $1/2$ of frame $0$ and at offset $9-q$ of
every frame. At those times the server of $B$ is idle or serves an $L$
job, or an $L$ job completes. Under old-waiters-first, one more $L$ job
can start at the arrival time of the $P$ job. In all cases the $P$ job
starts with a delay of at most $e$. The first $P$ job ends by offset
$5.5+e<6\le9-q$. A $P$ job that arrives at offset $9-q$ ends in
$[5-q,5-q+e]$ of the next frame. A $Q$ job has waited since offset $1/2$
of that frame and is served next, until a time in $[7-q,7-q+e]$. From
there to offset $9-q$, station $B$ can serve $L$ jobs only, for a time of
at least $2-e>1/2$. In frame $0$ it can serve $L$ jobs on $[0,1/2]$. Hence
in each frame $B$ serves $L$ jobs without a break for time $1/2=50e$, or
until none is left. This period ends by offset $1/2$ in frame $0$ and by
offset $6.5+e$ in later frames.

\emph{Deliveries.} The $L$ completions of $B$ are at least $e>2\epsilon$
apart, so each $L$ job reaches $A$ exactly $2\epsilon$ after its
completion. Let
\[
  D_j=\min\{\,n+j+1,\ 50(j+1)\,\}\qquad(0\le j\le m-1).
\]
At least $D_j$ jobs of class $H$ have reached $A$ by offset
$1/2+2\epsilon$ of frame $0$ if $j=0$, and by offset $6.5+e+2\epsilon<8$
of frame $j$ if $j\ge1$. This follows by induction on $j$: by the start of
frame $j$, station $B$ has received $n+j+1$ jobs of class $L$ in total,
and in frame $j$ it serves $50$ more or all that remain.

\emph{The $H$ jobs arrive in time.} Since $m\ge1$, we have $n+1\ge p$, and
so $D_0\ge p$. The $H$ jobs of frame $0$ start at offset $9-p\ge6$ or
later, which is after $1/2+2\epsilon$. Let $1\le j\le m-1$. Before frame
$j$, station $A$ has served $u_j=p+2(j-1)$ jobs of class $H$. The $H$ job
at offset $0$ of frame $j$ needs $D_{j-1}\ge u_j+1$, and the one at offset
$8$ needs $D_j\ge u_j+2$. Both hold, because $n=m+p-2\ge j+p-1$ gives
\[
  n+j\ \ge\ 2j+p-1=u_j+1,\qquad 50j\ \ge\ 2j+2\ \ge\ u_j+1,
\]
and adding $1$ to both sides of the first inequality and $50$ to the left
side of the second gives the bound for $D_j$.

\emph{Both schedules hold together.} Suppose that $A$ leaves its schedule
during the run, and let $t$ be the first tick at which this happens. No
$L$ job has started at $A$ before $t$, so no $H$ job has arrived at $B$ up
to and including $t$. Then $B$ has followed its schedule before $t$, and
by the previous paragraph the $H$ job needed at $t$ has arrived before
$t$. This is a contradiction.

\emph{Boundary state.} If $m\ge2$, then
$n+m-1=2m+p-3\le2m\le50(m-1)$, so $D_{m-2}=n+m-1$. All $L$ jobs that
arrived before frame $m-1$ have then left $B$ before that frame, and the
single new $L$ job of frame $m-1$ ends by offset $7-q+2e<9-q$. If $m=1$,
then $n=p-1\le2$. The $n+1\le3$ jobs of class $L$ end by offset
$3e<1/2$, and the $P$ job that arrives at $1/2$ ends by $5.5<9-q$. In both
cases $B$ is empty before offset $9-q$ of frame $m-1$. The last $P$ job
starts exactly at $9-q$ and has received service $q$ at the end of the
run. Station $A$ has served $p+2(m-1)=n+m$ jobs of class $H$, which are
all the $L$ jobs that $B$ received. It has $m$ waiting $L$ jobs of its
own, one from each frame. The last control jobs with offset $9+1/2$ are a
$P$ job for $A$ and a $Q$ job for $B$. This is boundary state $(m,q)$ with
the roles exchanged.

\emph{Completions at offset $e$.} In frame $0$, station $B$ starts an $L$
job at offset $0$. In frames $1,\dots,m-1$ it serves a $P$ job from the
start of the frame until offset $5-q\ge2$ or later. Station $A$ serves no
$L$ job during the run. At the start of frame $m$, station $A$ is free and
has only $L$ jobs, so it starts one and completes it at offset $e$.
\end{proof}

All service times and arrival offsets of $P$ and $Q$ jobs, and the start
times of $H$ jobs in the schedule of $A$, are multiples of $e$. Hence in a
run every $L$ completion is at a multiple of $e$.

\section{A controller made of queues}\label{sec:controller}

The controller consists of the detectors, one Boolean circuit for even
frames and one for odd frames, and stations that release the control jobs.
A \emph{probe} is a job of service time $d=\epsilon/10$ that a stream
releases once per period.

\subsection{Detectors}\label{subsec:det}
The detector of a station serves the completed $L$ jobs of that station
with service time $2\epsilon$ and high priority. It also serves one probe
per frame, which arrives at offset $e+\epsilon$ and has low priority. If
an $L$ job completes at offset $e$, it occupies the detector until
$e+2\epsilon$ and the probe departs at $e+2.1\epsilon$. Otherwise the
probe departs at $e+1.1\epsilon$. The detector is empty again before
offset $2e$, so the probe never delays an $L$ job. The detector
\emph{reports} its station in a frame if an $L$ job completes at offset
$e$ of the frame. By Lemma~\ref{lem:run}(2), the station that is not the
current sender is reported exactly when a new run starts.

\subsection{Gates}\label{subsec:gates}
We encode a bit by the arrival time of a job. For a reference offset $a$,
arrival at $a$ means $1$ and arrival at $a+\epsilon$ means $0$. An absent
job also means $0$. For the reference offset $e+1.1\epsilon$, the detector
probe thus encodes the negation of the report.

A gate is a station with reference offset $a$. Its probe arrives at
$a+0.5\epsilon$ and has the highest priority. There are three types.
\begin{itemize}
  \item A \emph{constant} gate has no input. The probe departs at
        $a+0.6\epsilon$.
  \item A \emph{NOR} gate has two input classes with service time
        $1.5\epsilon$. If an input arrives at $a$, the server is busy
        until $a+1.5\epsilon$ and the probe departs at $a+1.6\epsilon$.
        If no input arrives at $a$, the probe departs at $a+0.6\epsilon$.
  \item A \emph{unary} gate has one input class with service time
        $1.5\epsilon$. Its probe behaves as in a NOR gate and gives the
        negation of the input. The input job itself starts service when it
        arrives and departs at $a+1.5\epsilon$ or $a+2.5\epsilon$. It
        still carries its bit and can be used again.
\end{itemize}
For the reference offset $a+0.6\epsilon$, the probe thus encodes the
output of the gate. The probe never arrives at the same time as an input
or a completion of an input, so both rules give the same result. Each
gate is empty by offset $a+5\epsilon$.

To copy a bit, we send its job through a unary gate and send the probe of
that gate through a second unary gate. The probe of the second gate is the
copy. The job that leaves the first gate carries the bit to its next use.

\subsection{The circuit}\label{subsec:sched}
For a fixed program, steps 1 to 5 of Algorithm~1 define a Boolean function
of the memory bits and the detector reports. The memory consists of
\textit{ready}, \textit{just}, \textit{zero}, one bit for phase $2$, one
bit for phase $3$, three bits for each register ($\textit{snd}[r]$,
$q[r]=1$, $q[r]=3$), and one bit for each program line. We write this
function with the operations constant $1$, NOT and NOR, and copy each bit
as often as it is used. This gives a circuit of $G$ gates in which each
job that leaves a gate has at most one next use.
The complete definition of the circuit is in the Lean file
\texttt{CircuitIR}, and the complete definition of the network is in
\texttt{CircuitNetwork}.

Gate $g$ has reference offset $a_g=0.02+10g\epsilon$. The gates work one
after the other, and all of them are finished before offset $0.03$. A job
that must reach a later gate waits in service at its own \emph{delay}
station for the required time. The jobs that carry the new memory bits
wait in the same way for the circuit of the next frame, which has the
other parity. In frame $0$ no memory job arrives. All memory bits are then $0$,
and in particular \textit{ready} is false. Every delay is positive and less
than $10$. A delay station is used at most once per period $18$, so its jobs
never meet.

\subsection{Release of the control jobs}\label{subsec:selectors}
For each parity, each station of a pair and each of the classes $P$ and
$Q$, one \emph{selector} station turns bits of the circuit into the
release offset in~\eqref{eq:releases}. The possible offsets are
$6,7,8,9.5$ for $P$ and $0.5,9.5$ for $Q$. Let $r_0$ be the smallest one.
A probe of highest priority arrives at $r_0-d$, and its next visit is
class $P$ or $Q$ of the station. For each other offset $r$ there is one
input job. It arrives at $r_0-d-0.5\epsilon$ if $r$ is selected and
$\epsilon$ later if not, and its service time is $r-r_0+0.5\epsilon$. At
most one offset $r\ne r_0$ is selected. If none is selected, the probe is
served at once and departs at $r_0$, before the late input jobs arrive. If
$r$ is selected, its input job is in service until $r-d$ and the probe
departs at $r$. In one period a selector receives less than $10$ units of
work.

\subsection{One frame of the network}\label{subsec:frame}
Let $N$ be the network built in this way from a well-formed program. We
take the \emph{state at the start} of a frame $h\ge1$ after the
completions at this time and before the arrivals and new services, as in
the definition of a boundary state. We call it \emph{regular} with
controller memory $x$ if $x$ has \textit{ready} true and the following
holds.
\begin{itemize}
  \item The jobs in the delay stations, selectors and gates are those that
        occur when the previous circuit has computed the memory $x$ and
        the control jobs for $x$.
  \item Each pair $r$ is either at a run boundary, in boundary state
        $(n,q[r])$ with new receiver $\textit{snd}[r]$, or inside a run,
        in the state that the proof of Lemma~\ref{lem:run} gives after
        $j$ of the $m$ frames of a run with sender $\textit{snd}[r]$ and
        command $q[r]$, $1\le j<m$.
\end{itemize}
The \emph{current run length} of the pair is $n+2-q[r]$ in the first case
and $m$ in the second case. Inside a run the receiver has $j$ waiting $L$
jobs. The other waiting jobs of the pair are $L$ jobs of the sender and
$H$ jobs of the receiver. Their number is
$(n_0+j)-(p_0+2(j-1))=m-j$, where $(n_0,p_0)$ is the boundary state at the
start of the run.

\begin{proposition}\label{prop:frame}
Let $N$ be the network of a well-formed program. Under each of the two
rules:
\begin{enumerate}
  \item $N$ is admissible.
  \item The state at the start of frame $1$ is regular. Its memory is the result of
        step~1 of Algorithm~1, and every pair is at run boundary $(0,1)$.
  \item Let the state at the start of frame $h\ge1$ be regular with memory $x$, and
        let $n+2-q[r]\ge1$ for every pair at a run boundary $(n,q[r])$.
        Then the state at the start of frame $h+1$ is regular. Its memory is the
        result of Algorithm~1 on $x$, where $\textit{sw}[r]$ is true
        exactly for the pairs at a run boundary. Each pair at a run
        boundary starts a run of length $n+2-q[r]$, and each other pair
        continues its run.
  \item If all current run lengths in a regular state are at most $B$,
        then every station has at most $\max(5,B+4)$ jobs in this state.
\end{enumerate}
\end{proposition}
\begin{proof}
1. In one period a main station serves two jobs of each class, so its load
is $2(5+2+1+1/100)/18=89/100$. A detector receives $4.2\epsilon$ units of
work and a gate at most $3.1\epsilon$. Delay stations and selectors
receive less than $10$ units, and $10/18<89/100$. The other conditions
hold by construction.

2. Section~\ref{subsec:setup} gives the schedule of frame $0$.

3. Lemma~\ref{lem:run} and
Sections~\ref{subsec:det}--\ref{subsec:selectors} give the schedule of
each station during the frame, on the assumption that the other stations
follow theirs. All service times are positive. A job that completes at a
tick therefore started before that tick. By induction on the ticks, all
stations follow their schedules together.

4. At a run boundary the new sender has $n\le B+1$ waiting jobs. Inside a
run the two stations have $m\le B$ waiting jobs together. Each station has
at most one job in service. The bound for the other stations follows from
the schedules of Sections~\ref{subsec:det}--\ref{subsec:selectors}.
\end{proof}

\section{Simulation of a register program}\label{sec:reduction}

\subsection{Frame 0}\label{subsec:setup}
In frame $0$ the controller performs step~1 of Algorithm~1, and the
detector reports have no effect. In each pair, $A$ is the sender with
$q=1$ and $B$ is the receiver. Both stations serve an $L$ job on $[0,e)$.
The resulting $H$ jobs arrive at time $e+2\epsilon$ and are served until
$1+e+2\epsilon$. Station $B$ then serves the $Q$ job that arrived at $1/2$
and is empty from time $3+e+2\epsilon$ until the next arrivals at this
station, which start at time $9$. Station $A$ starts a $P$ job at
time $8$. At time $9$ this job has received one unit of service. A $Q$ job
for $A$ and a $P$ job for $B$ are due at $9+1/2$. This is boundary state
$(0,1)$ with new receiver $A$ and new sender $B$. The first run has length
$1$, so every register has value $0$.

\subsection{Three starts for each instruction}\label{subsec:protocol}
We say that a pair \emph{starts} in a frame if a run of this pair starts
there. A command $q$ that is set at one start takes effect at the next
start. The controller uses three starts of the addressed register $r$ to
execute one instruction. Let $M\ge1$ be the length of the run that begins
at the first start, so that the register value is $M-1$.
\begin{itemize}
  \item \emph{First start.} The command becomes $2$ and \textit{just}
        becomes true for one frame.
  \item \emph{Second start.} This is $M$ frames later, at boundary state
        $(M,2)$. The bit \textit{just} is still true if and only if
        $M=1$, that is, if the register value is $0$. The controller
        chooses the command $q$ for the instruction. It chooses $q=3$ only
        if $M\ge2$. The run that begins now has length $M+2-2=M$.
  \item \emph{Third start.} This is again $M$ frames later, at boundary
        state $(M,q)$. The run that begins now has the new length
        $M+2-q\ge1$. The command returns to $2$, and \textit{pc} moves to
        the next line of the program.
\end{itemize}
A register that is not addressed gets command $2$ at each start and keeps
its run length. After $\mathrm{HALT}$ this holds for all registers.

\begin{lemma}\label{lem:sim}
Let $\mathit{pc}_k$ and $v_k$ be the line and the register values of a
well-formed program after $k$ steps. Under each of the two rules, for
every $k$ there is a frame $h_k\ge1$ such that the state of $N$ at the
start of frame $h_k$ is regular with memory $\textit{pc}=\mathit{pc}_k$,
$\textit{phase}=1$ and \textit{just} false, and such that the current run
length of each pair $r$ is $v_k[r]+1$. In this state, each pair $r$ has
command $q[r]=2$ or is at run boundary $(0,1)$. If line $\mathit{pc}_k$ is
$\mathrm{HALT}$, then the same holds for every later frame with the same
values.
\end{lemma}
\begin{proof}
For $k=0$ take $h_0=1$ and use Proposition~\ref{prop:frame}(2). All pairs
are then at run boundary $(0,1)$. They start in frame $1$ and get command
$2$ there. For the step from $k$ to $k+1$, apply
Proposition~\ref{prop:frame}(3) to each frame until the third start of the
addressed register, and let $h_{k+1}$ be the next frame. The runs that
begin at the three starts have lengths $M$, $M$ and $M+2-q\ge1$, and the
third start sets the command to $2$. A register that is not addressed has
command $2$ at each start after frame $1$ and keeps its run length. Hence
$n+2-q[r]\ge1$ holds at every start. The run lengths are finite, so the
third start occurs. If the line is $\mathrm{HALT}$, then all pairs keep
their run lengths, and we take $h_{k+1}=h_k+1$.
\end{proof}

\paragraph{Example.}
Take the program with lines $0$: $\mathrm{INC}(0,1)$, $1$:
$\mathrm{DEC}(1,1,2)$, $2$: $\mathrm{HALT}$. Pair $0$ starts in frames
$1,2,3$, which are its three starts for line $0$, and then in frames
$5,7,9,\dots$ with run length $2$. Pair $1$ starts in every frame from
frame $1$ on. Line $1$ uses its starts in frames $4,5,6$. The bit
\textit{just} is true at the second of these, so \textit{pc} moves to
line $2$ in frame $6$.

\subsection{From recursively enumerable sets to programs}\label{subsec:regcomp}
Let $Z$ be recursively enumerable. There is a partial recursive code $c$
such that $n\in Z$ if and only if $c$ halts on input $n$. Let
$\mathrm{acc}(c,n,k)$ say that $c$ halts on input $n$ within evaluation
bound $k$. This predicate is primitive recursive in $(n,k)$, and $c$ halts
on $n$ if and only if it holds for some $k$.

Every primitive recursive function $g$ has a register subroutine with the
following property. If the work registers and the output register are $0$
at its start, then it ends with $g(x)$ in the output register and with all
other registers, including the register of the input $x$, unchanged. This
is proved by induction on the definition of $g$. The two arguments $n$ and
$k$ are coded as one number $x$. The program for $c$ and $n$ first puts $n$ into
register $0$ with $n$ instructions $\mathrm{INC}$. It then repeats the
following loop, where register $1$ is a clock that starts at $k=0$:
code $(n,k)$ as $x$, compute $\mathrm{acc}(c,n,k)$ and clear the register
of $x$, halt if the result is true, and otherwise add one to the clock. Only the first part and the line numbers depend on $n$. The
program halts if and only if $n\in Z$. If it does not halt, the clock
takes every value $k\in\mathbb{N}$.

\subsection{Proof of Theorem~\ref{thm:main}}\label{subsec:proof}
\emph{Part 2.} Let $f(n)$ be the network of the program for $c$ and $n$.
It is admissible by Proposition~\ref{prop:frame}(1).

Let $n\in Z$. The program halts. By Lemma~\ref{lem:sim} there is a frame
from which on the states at the starts of all frames are regular with
constant run lengths. By Proposition~\ref{prop:frame}(4) the number of jobs in these
states is bounded. Each frame adds a fixed number of new jobs, and only
finitely many frames come earlier. Hence $f(n)$ is stable from the empty
state under both rules.

Let $n\notin Z$. The clock takes every value $k$. By Lemma~\ref{lem:sim}
there is, for each $k$, a regular state in which the pair of register $1$
has run length $k+1$. The two stations of this pair then have at least $k$
waiting jobs together. This holds inside a run, where they have $k+1$. At
a boundary $(n',2)$ we have $n'=k+1$. The lemma allows only one other
boundary, $(0,1)$, and there $k=0$. Hence
$f(n)$ is not stable from the empty state under either rule.

The function $f$ is computable, because each step from $n$ to the program,
the circuit and the network is a primitive recursive operation on lists.

\emph{Part 1.} Fix a rule. Whether a network is admissible can be decided,
so take an admissible network. A state consists of
the time modulo $18K$, the ordered list of waiting jobs with their
remaining routes, and the list of services with their residual times.
There are finitely many remaining routes and residual times. If the number
of jobs is bounded, then only finitely many states occur, and some state
occurs at two different ticks. Conversely, the state at one tick
determines the next state. If a state occurs twice, then the trajectory is
periodic from there on, and the number of jobs is bounded. A search for
two ticks with equal states therefore halts exactly on
$\mathrm{Stable}(o)$. \qed

\paragraph{Growth.}
If $n\notin Z$, then the stocks in $f(n)$ grow slowly. By
Lemma~\ref{lem:run}, the lengths of consecutive runs of a pair differ by
at most one, and the first run has length $1$. A pair therefore needs at
least $m(m-1)/2$ frames before a run of length $m$ starts, and its stock
does not grow linearly in time. We make no claim about random or perturbed
arrival and service times.

\section{The model of Gamarnik and Katz}\label{sec:gk}

This section is not formalized. In Section~2.1 of~\cite{GK2009}, each
class $i$ has a buffer of finite or infinite capacity, a deterministic
rational service time, and at most one external arrival process, with
arrivals at times $b_i+\ell a_i$, $\ell=0,1,2,\dots$, for rational $a_i$
and $b_i$. A zero-one matrix with row sums at most one and spectral radius
less than one gives the next class of each job. A policy $\theta$ is a
priority order of the classes at each server. For a network
$\mathcal{Q}$, a triplet $(\mathcal{Q},\theta,Q(0))$ with initial queue
lengths $Q(0)$ is stable if the total number of jobs is bounded over time.

\begin{proposition}\label{prop:gk}
For every recursively enumerable set $Z$ there is a computable map from
$n\in\mathbb{N}$ to pairs $(\mathcal{Q}_n,\theta_n)$ in the model
of~\cite{GK2009}, with only infinite buffers, positive rational service
times and load at most $89/100$ at every server, such that
$(\mathcal{Q}_n,\theta_n,0)$ is stable if and only if $n\in Z$.
\end{proposition}
\begin{proof}
Take the network $f(n)$ of Theorem~\ref{thm:main}. Divide all ticks by $K$
and delay all arrivals by the same time $1$, so that the network is empty
on $[0,1)$. We check the conditions of the model.

\emph{Arrivals.} Each class $L$ receives its external arrivals from two
streams with phases $0$ and $9$, which form one process of period $9$. All
other streams start at a probe, and each of them has its own class.

\emph{Routing.} Each class has its own fixed next visit, if any. A class
$L$ is followed by its detector class and then by class $H$ of the other
station. A selector probe is followed by a class $P$ or $Q$. Each input of
a gate or selector has its own class and its own delay class before it. A
detector probe or gate probe goes to the delay class and then the input
class of the one place where its bit is used, if there is one. The input of a unary gate
goes on to the delay class of the one later gate of the same circuit that
uses it next, if there is one. All other jobs leave the network. Each job
that goes on from an input class thus moves to a gate with a larger number
in the same circuit, and no class leads back to a probe class. Therefore
no class can be reached from itself, and the routing matrix is nilpotent.

\emph{Dynamics.} All arrival and service times are multiples of $1/K$, so
all events happen at ticks. When a service ends at time $t$, the policy
takes a job from the class of highest priority with $Q_i(t)>0$. If
$Q_i(t)$ includes the jobs that arrive at time $t$, this is
arrivals-first. If it does not, this is old-waiters-first. We read the
model so that a server that is idle when several jobs arrive takes one of
the highest priority, as in both of our rules. All jobs of a class have
the same remaining route, so the order of simultaneous arrivals within a
class does not change the number of jobs. The claim follows from
Theorem~\ref{thm:main} for either reading.
\end{proof}

With an undecidable set $Z$, Proposition~\ref{prop:gk} proves the
conjecture of~\cite{GK2009} for their Theorem~1, in which the initial
state is part of the input. They also define stability of a pair
$(\mathcal{Q},\theta)$, which requires stability for every initial state.
Our results do not cover this notion.

\section{Verification}\label{sec:verify}

The Lean files and a Python replay are in the folder
\begin{center}
\footnotesize\mbox{\url{\codeurl}}
\end{center}
From this folder, run
\begin{verbatim}
(cd lean && lake exe cache get)
bash lean/check.sh
sh checks/replay.sh
\end{verbatim}

\paragraph{Lean.}
The file \texttt{candidate/formal/Challenge.lean} contains the model of
Section~\ref{sec:model} and the statement \texttt{Challenge.frozen}. Its
SHA-256 value is
\begin{center}
{\footnotesize\texttt{6e66c4e510c96489637cbda9862bdd2d50b4a52c0ded3e50fa5ec252f45d4fb9}}.
\end{center}
The script \texttt{lean/check.sh} checks this value and the pinned Mathlib
commit. It compiles all $43$ files in \texttt{candidate/formal} with
Lean~4.32.2 and stops on a warning. It then checks
\texttt{example : Challenge.frozen := @Solution.answer} in a new file that
imports only \texttt{Challenge} and \texttt{Solution}. It fails if
\texttt{Solution.answer} depends on an axiom other than \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}, which are the standard
axioms of Lean. Table~\ref{tab:lean} lists the Lean counterparts of the
statements in this paper.

\begin{table}[t]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.33\linewidth}>{\raggedright\arraybackslash}p{0.60\linewidth}}
\toprule
Statement & Lean declaration (file)\\
\midrule
Model, Section~\ref{sec:model} &
\texttt{Challenge.Network}, \texttt{Challenge.step},
\texttt{Challenge.bounded}, \texttt{Challenge.stableInstance}
(\texttt{Challenge})\\
Theorem~\ref{thm:main} &
\texttt{Challenge.frozen} (\texttt{Challenge}),
\texttt{Solution.answer} (\texttt{Solution})\\
Algorithm~1, steps 1--4 &
\texttt{QueueController.step} (\texttt{ControllerSpec})\\
Lemma~\ref{lem:run}(1) for one pair with control jobs from external streams,
only for $m\le2$ &
\texttt{QueueLocal.pair\_run\_transition} (\texttt{RunTransition})\\
Gates and selectors, Section~\ref{sec:controller} &
\texttt{QueueLocal.gate1\_feed}, \texttt{gate2\_feed},
\texttt{releaseP\_feed} (\texttt{CircuitGadgets})\\
The circuit computes Algorithm~1 &
\texttt{QueueCircuit.controllerCircuit\_correct}
(\texttt{ControllerCorrect})\\
Proposition~\ref{prop:frame}(1) &
\texttt{QueueCircuit.compileNetwork\_admissible}
(\texttt{CircuitNetwork})\\
Proposition~\ref{prop:frame}(2), (3), (4) &
\texttt{QueueCircuit.frame0\_closed}, \texttt{frame\_step},
\texttt{frameCut\_qPop\_le} (\texttt{NetworkFrame})\\
Lemma~\ref{lem:sim} &
\texttt{QueueCircuit.syncFirst\_run}, \texttt{syncFirst\_halt\_forever}
(\texttt{NetworkSim})\\
Programs, Section~\ref{subsec:regcomp} &
\texttt{QueueCircuit.compileProg}, \texttt{natPrimrec\_computable},
\texttt{compileProg\_halts\_of\_halts},
\texttt{compileProg\_unbounded\_of\_not\_halts}
(\texttt{RegisterCompiler})\\
Bounded and unbounded cases, Section~\ref{subsec:proof} &
\texttt{QueueCircuit.compiled\_bounded\_of\_halts},
\texttt{compiled\_unbounded\_of\_unbounded\_reg} (\texttt{NetworkSim})\\
$f$ is computable &
\texttt{QueueCircuit.compile\_computable} (\texttt{CompilePrimrec})\\
Theorem~\ref{thm:main}, part 1 &
\texttt{QueueComputability.repeatTest\_spec}, \texttt{first\_conjunct}
(\texttt{Computability})\\
Lemma~\ref{lem:run}(1) for one pair with $m\ge3$,
Lemma~\ref{lem:run}(2) for one pair, the paragraph ``Growth'' in
Section~\ref{subsec:proof}, Proposition~\ref{prop:gk} &
proved on paper only\\
\bottomrule
\end{tabular}
\caption{Lean counterparts. A name without a prefix has the same prefix as
the name before it.}
\label{tab:lean}
\end{table}

The proof of \texttt{Solution.answer} uses every theorem in
Table~\ref{tab:lean} except the one for Lemma~\ref{lem:run}(1). That
theorem, \texttt{pair\_run\_transition}, is a separate check of the lemma
for a network that consists of one pair and its two detectors. It takes the
external arrivals in each frame of the run as hypotheses. With period $18$
and $e=1/100$, the external arrivals in frame $2$ are the same as in frame
$0$. For $m\ge3$ the hypotheses contradict this, because at offset $1/2$
the sender must receive a $P$ job in frame $0$ and a $Q$ job in frame $2$.
The theorem therefore covers only runs of one or two frames. For $m=2$ the
hypotheses give the sender a load of at least $17/18$, so the network is not
admissible. For $m\ge3$, Lemma~\ref{lem:run}(1) for one pair is proved on
paper only. For the pairs inside the network, \texttt{frame\_step} proves
the run rule one frame at a time, for every run length.

In Lean, the state at a frame start is taken before the first tick of the
frame is processed. A residual service time is therefore one tick larger
there than in the boundary state of Section~\ref{sec:pair}, and a job that
completes at the frame start is still in service.

\paragraph{Python replay.}
The replay in \texttt{candidate/paper/replay} uses only the Python
standard library and is not part of the proof. It simulates single pairs
as in Lemma~\ref{lem:run}. It also simulates networks for small programs
under both rules. These networks come from a separate compiler written in
Python, with a different gate spacing and a different set of stations.
They are not the output of the Lean function \texttt{QueueCircuit.compileNetwork}.

\paragraph{Earlier versions.}
This paper revises
\href{https://doi.org/10.5281/zenodo.25511645}{version~2}
(doi:10.5281/zenodo.25511645).
\href{https://doi.org/10.5281/zenodo.25489238}{Version~1}
(doi:10.5281/zenodo.25489238) has no Lean proof.
Theorem~\ref{thm:main} and the Lean files are the same as in version~2.
This version corrects descriptions of the construction and of the replay.
It also corrects a claim about Lean: version~2 cited
\texttt{pair\_run\_transition} for the run rule without a limit on the run
length, but with period~18 and $e=1/100$ this theorem covers only runs of one
or two frames.
It omits a remark on Turing machines, the bound $O(\sqrt{1+t})$ on the
number of jobs, and an
appendix on first-in-first-out networks with loss at some classes. The proof of recursive enumerability
in that appendix does not cover arrival phases beyond the first period.

\paragraph{Research-system disclosure.}
Beyond, an AI research system operated by Nth Research Collective,
assisted with the construction, proof development, Lean formalization and
replay code.


\begin{thebibliography}{9}
\small\setlength{\itemsep}{2pt}
\bibitem{G2002} D.~Gamarnik.
On deciding stability of constrained homogeneous random walks and queueing systems.
\emph{Math. Oper. Res.}, 27(2):272--293, 2002.
\href{https://doi.org/10.1287/moor.27.2.272.321}{doi:10.1287/moor.27.2.272.321}.

\bibitem{GK2009} D.~Gamarnik and D.~Katz.
On deciding stability of multiclass queueing networks under buffer priority scheduling policies.
\emph{Ann. Appl. Probab.}, 19(5):2008--2037, 2009.
\href{https://doi.org/10.1214/09-AAP597}{doi:10.1214/09-AAP597}.

\bibitem{GK2015} D.~Gamarnik and D.~Katz.
The stability of the deterministic Skorokhod problem is undecidable.
\emph{Queueing Syst.}, 79(3--4):221--249, 2015.
\href{https://doi.org/10.1007/s11134-014-9424-8}{doi:10.1007/s11134-014-9424-8}.
\end{thebibliography}
\end{document}